\documentclass[11pt]{article}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=1\fi
\usepackage[letterpaper,hmargin=1.05in,vmargin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,xcolor}
\usepackage{hyperref,bookmark}
\definecolor{sea}{HTML}{006461}
\definecolor{ink}{HTML}{163B57}
\hypersetup{colorlinks=true,citecolor=sea,linkcolor=ink,urlcolor=sea,
  pdftitle={Robust mean estimation at every confidence up to breakdown},
  pdfauthor={Joshua Nunley}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\para}[1]{\par\medskip\noindent\textbf{#1}\enspace}
\newcommand{\NN}{\mathcal N}
\newcommand{\RR}{\mathbb R}
\newcommand{\EE}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\one}{\mathbf 1}
\newcommand{\ps}[2]{\langle #1,#2\rangle}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\op}{\mathrm{op}}

\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\Bin}{Bin}

\title{Robust mean estimation at every confidence\\up to breakdown}
\author{Joshua Nunley}
\date{January 2027}
\begin{document}
\maketitle
\begin{abstract}
An adversary sees $n$ independent vectors with common mean and covariance matrices bounded by $\Sigma$, then replaces up to $k<n/2$ vectors. How much information survives when just $h=n-2k$ positions must be common to two explanations of the sample? For $r=\lceil h/2\rceil$ and failure probability $0<\delta\le1/3$, we find that the squared minimax Euclidean radius is, up to universal factors,
\[
 \frac n{h^2}\tr(\Sigma)\,\delta^{-1/h}
 +\frac n{h}\left(\frac{\tr(\Sigma^r)}{\delta}\right)^{1/r}
 -\norm{\Sigma}_{\op}.
\]
A deterministic polynomial-time estimator attains this rate given either $k$ or a constant-factor estimate of the operator scale. With neither input, adaptation costs one additional operator norm in the rate for procedures exact at zero variance. A finite game compares proposed locations by deciding which observations reveal a direction and which confirm it. A weighted filter and a search over subset means supply the locations. The operation count is independent of input magnitudes. The lower bounds use a common subsample of rare observations and an attack on a single coordinate selected after sampling.
\end{abstract}
\section{The price of a small overlap}

Suppose two teams each claim to have found the uncorrupted part of a data set. Each keeps $n-k$ of its $n$ rows. They need agree on only $n-2k$ of them. If these common observations were fresh draws, their number would determine the usual sampling error. An adversary can instead preserve the same rare observations for both teams. Moreover, the rows that give evidence about a large error in one direction may have been used to choose that direction in the first place.

\subsection{Model and result}

Let $n,d\ge1$. Clean observations $X_1,\dots,X_n$ in $\RR^d$ are independent with the same unknown mean $\mu$ and individual covariance matrices bounded above in positive semidefinite order by $\Sigma$. After observing the array, an adversary may replace up to $k$ whole rows arbitrarily, leaving the other positions unchanged. Write $x_i$ for the reported rows. The adversary may know the law. Both the adversary and the estimator may use randomness, with the estimator's private coins independent of the experiment.

For fixed $\Sigma$, write $R_\delta$ for the infimum of radii $R$ for which some estimator has
\[
         \PP\{\norm{\widehat\mu-\mu}>R\}\le\delta
\]
for every allowed experiment. Here and below the norm on vectors is Euclidean. Unless otherwise stated $0<\delta\le1/3$, $0\le k<n/2$ is integral, and
\[
\begin{aligned}
 h&=n-2k,& r&=\lceil h/2\rceil,& q&=n/h,& u&=\delta^{-1/h},\\
 D&=\tr\Sigma,& H&=\tr(\Sigma^r),&\lambda&=\norm{\Sigma}_{\op},&
 L&=\log(1/\delta).
\end{aligned}
\]
Logs are natural unless indicated. Set
\begin{equation}\label{eq:rate}
 B=B(k,\Sigma,\delta)=q\left(\frac{D u}h+(H/\delta)^{1/r}\right),
 \qquad F=B-\lambda .
\end{equation}

\begin{theorem}\label{thm:main}
Up to positive universal constants $R_\delta^2\asymp F$. In detail,
\begin{enumerate}
\item The lower bound holds for i.i.d.\ observations of covariance exactly $\Sigma$, even with $k$ and $\Sigma$ known.
\item With $k$ supplied, or with a number $b_0$ satisfying $\lambda\le b_0\le2\lambda$ supplied in its place, a deterministic estimator attains squared error at most $CF$. No other information on $\Sigma$ is needed.
\item With neither input, a deterministic estimator attains $CB$. For each $(k,\Sigma)$ the worst-case squared radius of any such uncalibrated rule is at least $cB$ if it is required to be exact with probability $1-\delta$ or more whenever the variance is zero, for all allowed budgets. This lower bound holds even with i.i.d.\ clean rows of covariance exactly $\Sigma$.
\end{enumerate}
For fixed clean laws, ceiling and $\delta$, there is one event of probability at least $1-\delta$ in the clean sample on which the upper bounds hold for all allowed budgets and all their permitted edits. For the calibrated procedures the corresponding correct input must be supplied. The algorithms use a number of real field operations and comparisons polynomial in $n,d$, independent of the numerical magnitudes. They are Borel measurable and take polynomial time in the total binary input length on rational data, confidence and calibration inputs.
\end{theorem}

A symmetric factor-two scale estimate can be doubled to give a one-sided factor-four estimate, which changes only constants in the proof. The guarantees concern estimation. The procedure need not know its error bound. When $\Sigma=0$ a strict majority reports the mean exactly. When $2k\ge n$, even two arbitrarily distant translated copies of the same experiment can be coupled to one report by retaining complementary groups of at most $k$ from each. No finite uniform radius is then possible.

\subsection{Reading the bound}

If $\lambda>0$, then $\lambda^r\le H\le D\lambda^{r-1}$. For $k+L\le c n$ with a sufficiently small absolute $c>0$, the rate is
\[
                       F\asymp (D+(k+L)\lambda)/n .
\]
Indeed $q-1=2k/h$, and $e^{L/r}-1\asymp L/n$ in this range. For the upper bound also use $(D/\lambda)^{1/r}-1\le(D/\lambda-1)/r$. When $k+L>cn$, we have $B\asymp F$ since $\log(B/\lambda)\ge\log q+L/r$. At fixed confidence near breakdown and $\Sigma=I_d$, this gives
\[
                            F\asymp nd/h^2+n/h .
\]
In particular the dimension contribution becomes negligible relative to the second term when $h/d$ tends to infinity. A single common position can cost a factor of order $n$ in squared error over a single fresh observation.

The trace power matters for anisotropic data. Take $n=h=3$ and eigenvalues $1$ and $m^2$ copies of $1/m$. Then $D=m+1$ and $H=2$. At $\delta=m^{-12}$, for large $m$, the answer is of order $m^6$. Replacing $H$ with $D\lambda^{r-1}$ would introduce an unbounded loss. Even in one dimension changing the exponent from $1/\lceil h/2\rceil$ to $2/h$ for odd $h$ can have an unbounded effect as $\delta$ decreases.

\para{Proof outline.}
The two lower bounds in Section~\ref{sec:lower} use different experiments. For estimation we separate the tasks of comparing and finding locations. A product bound for selected rows gives a polynomial comparison between any two sites, each with its own declared budget. The argument uses a strategy with access to the truth, but the algorithm computes only the winner of a finite game with public rules. It suffices to generate a list with one accurate site bearing the correct budget. The weighted filter of Sections~\ref{sec:weight}--\ref{sec:filter} does this through $L$ of order $h^2$. At smaller failure probabilities the only case requiring further refinement has $n=O(\log d)$. There an averaging argument yields an accurate subset mean, and even checking all subsets takes polynomial time. Finally block averages recover the subtraction in \eqref{eq:rate}. The polynomial degrees and constants can be very large.

\section{Earlier guarantees and the overlap parameter}\label{sec:prior}

\para{Ordinary confidence.}
Subgaussian performance under second moments and robustness to sample replacement have an extensive literature. In the ordinary range the terms of our rate are familiar from trimmed means, stability and block methods \cite{lm,dkp,dl,or}. Trimming a fixed number of observations to account for confidence can matter at the endpoint. For example, the trimming level in \cite[Theorems 3.1 and 4.1]{or} must accommodate the replacements plus a confidence allowance and stay strictly below half the sample. There is no such positive integer allowance if $h=1$.

For anisotropic Gaussian observations Minasyan and Zhivotovskiy \cite{mz} study strong contamination under that distributional hypothesis. In the heavy-tailed setting Peng, Prasadan and Neykov \cite[Theorems 4.4 and 5.3]{ppn} give results under star-shaped constraints for contamination fractions below $1/32$. Here the parameter space is unrestricted and we allow any integer number of replacements strictly below half.

The idea of selecting a site by controlling which other sites can defeat it is classical. For instance, Lugosi and Mendelson \cite[pp.~4--6]{tourney} use blockwise distance comparisons and minimize the diameter of a set of competitors. The issue here is to construct a polynomial comparison that survives an overlap of one row at arbitrary confidence, even when the two sites use unequal budgets.

\para{Near one half.}
Zhu, Jiao and Steinhardt \cite[Theorem 4.2]{zjs} and Hopkins, Li and Zhang \cite[Proposition 5.2, Theorem 6.3 and Appendix E, Algorithm 6]{hlz} give earlier breakdown guarantees. We use the ideas of spectral filtering, multiplicative downweighting, median centering, and comparison of directional and matrix tests. Compare also \cite[Proposition 1]{dl} and \cite[Lemmas 2.2--2.4]{dkp}. Our filter starts with weights chosen from a pilot estimate, ignores scores below a cutoff and runs to half its initial mass. Its analysis tracks the mass already lost and the mass far from a projection median in one matrix test.

Chen, Narayanan Sridharan and Steurer \cite{cns} use overlap for identifiability and give an efficient sum-of-squares method. We specify the finite-sample issue carefully. With identity covariance bound, Theorem 1.2 of their preprint displays error of order
\begin{equation}\label{eq:prior}
           \sqrt{\frac{\varepsilon}{1-2\varepsilon}}+
                   \sqrt{d/n}
\end{equation}
at success probability $0.99$, for $n=\Omega(d\log d)$ and contamination fraction $\varepsilon$. For $\varepsilon=k/n$, dependence on the range of $n$ for a fixed $\varepsilon$ is important. To transfer a deterministic bound on a large subset to a population guarantee one has to account for how many of the $h$ common rows the subset selection can lose. See the discussion following that theorem, Lemma C.4 and Appendix C.5 of the cited version. Removing a fixed fraction of the sample can exhaust the overlap.

For clarity, a reading of \eqref{eq:prior} uniform in $k$ with both constants independent of $k/n$ would be impossible. Take odd $n$ arbitrarily large compared with $d\log d$, $k=(n-1)/2$, and a hidden vector of independent fair bits. Each row copies the bits, flipping each independently with probability $\theta=1/(nd)$. Multiply by $1/\sqrt{\theta(1-\theta)}$. Given the bits, the rows are i.i.d.\ with covariance $I_d$. Exactly one flip occurs with probability $(1-1/(nd))^{nd-1}>1/e$. Its column contains one or $n-1$ ones. By editing uniformly chosen positions of that column one may make it have $k$ ones, at cost at most $k$. The locations of the remaining ones in the report are uniform under either bit. Even given the selected column one cannot identify that bit better than by guessing, yet the two means are separated by order $\sqrt{nd}$. This rules out the uniform interpretation as $d$ grows. The example addresses neither an empirical covariance premise nor a range depending on fixed $\varepsilon$. We use only the cited preprint for this comparison.

\para{Lower bounds.}
The effective sample size and conditional symmetrization argument for robust Gaussian estimation are due to Peng and Neykov \cite[Lemma 2.1 and Remark 2.1]{pn}. Hammami \cite[Section 8.3, (36)]{hammami} treats anisotropic Gaussian noise. In Section~\ref{sec:lower} we apply this idea after selecting the common rows from the rare part of a mixture. Their effective variance also changes with $h$ and $\delta$. For the other term we build on the parity and coordinate testing mechanisms of Aden-Ali et al.\ \cite[Theorems 3.4 and 4.4]{aa}. Choosing one column after sampling, with a different error allocation on every eigendirection, makes the bound apply to strong whole-row replacement. No independence of coordinates is used in the upper bound.

\section{Two experiments giving the lower bound}\label{sec:lower}

We assume $\lambda>0$ and work on the positive eigenspace, with eigenvalues $\lambda_j>0$. Use zero coordinates on the nullspace. A failure probability larger than $\delta$ averaged over a prior suffices since the worst parameter does at least as badly. In each construction the conditional clean law is i.i.d.\ with covariance exactly $\Sigma$.

\begin{lemma}\label{lem:bin}
There is an absolute $C_{\rm bin}\ge4$ such that for $1\le a\le n$, $0<\rho\le 1/3$ and $p=\min(1,C_{\rm bin}(a/n)\rho^{1/a})$,
\[
           \PP\{\Bin(n,p)\ge a\}\ge\min(0.95,8\rho).
\]
If $a\le n/2$ and $p\le1/100$, restricting the count to $[a,n-a]$ retains at least $0.98$ times this bound.
\end{lemma}
\begin{proof}
For $p=1$ the first claim is immediate. For $np\ge16a$ use the binomial lower-tail Chernoff bound. Otherwise $C_{\rm bin}\rho^{1/a}<16$. If $p\le1/2$ the probability of exactly $a$ successes is at least $(n/a)^a p^a e^{-2np}\ge (C_{\rm bin}e^{-32})^a\rho$. If $p>1/2$ the first $a$ trials all succeed with probability at least $2^{-a}>(C_{\rm bin}/32)^a\rho$. Finally, after $n-a$ the ratio to the preceding mass is at most $1/99$, so the total discarded tail is at most $1/98$ times the mass at $n-a$.
\end{proof}

\subsection{Rare rows shared by two experiments}

Take $p$ from Lemma~\ref{lem:bin} with $a=h,\rho=\delta$. Use the mixture
\[
       X_i=\mu\quad\text{with probability }1-p,\qquad
       X_i\sim\NN(\mu,\Sigma/p)\quad\text{otherwise}.
\]
Use prior $\NN(0,\Sigma/(hp))$ for $\mu$. On having at least $h$ Gaussian draws, select $h$ of their indices uniformly. Conditional on this event and the indices, their values are $h$ independent Gaussian readings given $\mu$. The posterior based on these values and the selection has covariance $\Sigma/(2hp)$.

Given this selection, the adversary draws a second mean from that posterior. Of the remaining $2k$ positions it keeps a uniformly random $k$ unchanged, and fills the other $k$ by an independent simulation under the second mean. It uses the \emph{marginal law of these $k$ positions} given that mean, the selection event, the selected indices and their readings. It need not treat the unselected mixture indicators as independent. The adversary may recognize the mixture indicators using the true mean almost surely. Off the selection event it need do nothing.

Conditional on the shared data and selection, the two means are independent posterior draws. Given each mean its part of the remaining report uses the same conditional kernel up to permuting positions. Exchanging the two means and the two groups preserves the law of the report, and also that of any randomized estimate based on it. The difference of the means has law $\NN(0,\Sigma/(hp))$. For independent standard normals $g_j$,
\[
 \PP\left\{\sum_j\lambda_j g_j^2\le\epsilon D\right\}
 \le e^{s\epsilon}\prod_j(1+2s\lambda_j/D)^{-1/2}
 \le e^{s\epsilon}(1+2s)^{-1/2}.
\]
Choose $s$ large and then $\epsilon$ small to make this less than $0.05$. The means are thus separated by more than $2c\sqrt{D/(hp)}$ with conditional probability above $0.95$ for an absolute $c>0$. Symmetry forces at least half that failure probability at radius $c\sqrt{D/(hp)}$. Multiplication by the selection probability in Lemma~\ref{lem:bin} gives more than $\delta$. Since $1/p\ge qu/C_{\rm bin}$ this proves
\begin{equation}\label{eq:trace}
                        R_\delta^2\gtrsim qDu/h .
\end{equation}
The two means here are random conditional on the common data. A comparison of two fixed means would miss the dimension effect.

\subsection{One column chosen after sampling}

Put $V=q(H/\delta)^{1/r}$. Suppose first $V\ge100 C_{\rm bin}\lambda$. Independently in each coordinate choose a fair bit. Each clean row copies it with independent probability of a flip
\[
   \rho_j=\delta\lambda_j^r/H,\qquad
   \theta_j=C_{\rm bin}(r/n)\rho_j^{1/r}
             = C_{\rm bin}(r/h)\lambda_j/V\le1/100 ,
\]
where $\rho_j$ is the allocated failure probability and $\theta_j$ the flip probability. Multiply the observed bit in column $j$ by $\sqrt{\lambda_j/(\theta_j(1-\theta_j))}$. The two possible means in every column differ by at least $c\sqrt V$.

If $k>0$ or $n$ is even then $r\le n/2$. A column is usable when the number of flips lies in $[r,n-r]$. The count of its ones is then within $k$ of $\lfloor n/2\rfloor$, since $r=\lceil n/2\rceil-k$. Edit uniformly chosen positions of the first usable column to reach that count. Changing one entry of a row is permitted by whole-row replacement. Conditional on the chosen index the bit remains fair. The output column is uniform over words of the fixed count by permutation invariance, and the other columns carry no information about that bit. In particular, even with the chosen index revealed, estimation within $c\sqrt V/3$ fails with probability at least one half conditional on a usable column.

Usability events are independent with probabilities at least $0.98\min(0.95,8\rho_j)$ by Lemma~\ref{lem:bin}. If any term attains the cap it suffices. Otherwise the probability of some usable column is at least $1-e^{-7.84\delta}>2\delta$, by concavity on $[0,1/3]$.

When $k=0$ and $n$ is odd the optimal test in each column is majority vote. Its error is at least $\theta_j^r\ge4\rho_j$, by considering flips in the first $r$ positions. The posterior factors across columns, so failure to recover all bits has probability at least $1-e^{-4\delta}>\delta$. This proves the required lower bound when $V$ is large.

\para{Smaller $V$.}
If $V<100 C_{\rm bin}\lambda$, $q$ is bounded, $r\gtrsim n$, and
\[
 V-\lambda\lesssim\lambda\log(V/\lambda)
 \lesssim \lambda\frac{k+L+\log(D/\lambda)}n
 \lesssim \frac{D+(k+L)\lambda}{n}.
\]
Equation~\eqref{eq:trace} covers $D/n$. Even without edits the two Gaussian means $\pm c\sqrt{\lambda L/n}$ in a top eigendirection give testing error $\PP\{g_1>c\sqrt L\}>\delta$ for sufficiently small universal $c$. This follows from the normal tail lower bound for large $L$ and continuity on bounded $L\ge\log3$. Finally for $k\ge1$ use a law zero in this direction except with probability $p=k/(10n)$, when it is $\pm\sqrt{\lambda/(p(1-p))}$ with sign fixed by a fair hidden bit. Fill other coordinates independently with centered normals of their prescribed variances. With probability at least $0.9$ the adversary can erase all nonzero entries in this direction, making the report independent of the sign. The half separation of the means is at least $\sqrt{\lambda k/(10n)}$. Together these bounds prove the lower bound in Theorem~\ref{thm:main}.

\section{A simultaneous bound for selected rows}\label{sec:histories}

We give the upper bound first for positive definite $\Sigma$. The algorithm will not use this matrix. In Sections~\ref{sec:histories}--\ref{sec:assembly} let $0<\varepsilon\le1/3$ be a failure probability, and put
\[
       b=B(k,\Sigma,\varepsilon),\qquad v=\varepsilon^{-1/h}.
\]
The constants in $\lesssim$ and $\gtrsim$ are absolute. The original residual at position $i$ is $Y_i=X_i-\mu$.

Consider any $\ell$ distinct positions in increasing order, optionally moving one to the beginning and one to the end. Mark any subset as updates. Just before a position $i$, let $P_i$ project orthogonally onto the span of the preceding updates' residuals. Write
\[
       V_i=(I-P_i)Y_i,\qquad
       \Lambda_i=\norm{P_i\Sigma P_i}_{\op}.
\]
At an update with $V_i\ne0$ append $V_i/\norm{V_i}$ to an initially empty basis. For $c$ in the Euclidean unit ball of $\RR^\ell$, let $w_i$ be the combination of the current basis with the initial segment of $c$ of the corresponding length, before any update at $i$.

\begin{lemma}\label{lem:product}
With probability at least $1-\varepsilon$, simultaneously for every such selection, order, marking and $c$,
\begin{equation}\label{eq:product}
 \prod_i\frac{\ell}{n}\left(1+
  \frac{\norm{Y_i}^2}{D}
  +\frac{V_i^\top\Sigma^{r-1}V_i}{H}
  +\frac{\ps{w_i}{Y_i}^2}{\Lambda_i}\right)
              \le C_0^\ell/\varepsilon .
\end{equation}
The last term is zero if the basis is empty.
\end{lemma}

\begin{proof}
Fix the discrete choices and $c$. The factors in parentheses have conditional expectations at most four given the preceding rows. For the third term write $Q=I-P_i$. In an eigenbasis with eigenvalues $\sigma_j$, the conditional numerator in expectation is at most
\[
 \tr(\Sigma^{r-1}Q\Sigma Q)
   =\sum_{j,l}\sigma_j^{r-1}\sigma_l Q_{jl}^2
   \le \sum_{j,l}
     \frac{(r-1)\sigma_j^r+\sigma_l^r}{r} Q_{jl}^2
   \le H .
\]
Here each row and column of $Q$ has squared norm at most one. The last term in \eqref{eq:product} uses $\norm{w_i}\le1$ and its membership in the preceding span.

For uniformity, the key is to average over the coefficient direction. For each realization, expand the product. Every summand is a nonnegative constant times the square of a homogeneous polynomial of degree $a\le\ell$ in $c$. Its maximum on the ball is at most $4^\ell$ times its average over the unit sphere. Indeed, for an orthonormal basis of the restrictions of degree-$a$ homogeneous polynomials with respect to uniform probability on that sphere, the pointwise sum of squares is invariant under rotations. Its constant value is the dimension, at most $\binom{\ell+a-1}{a}\le4^\ell$. Apply Cauchy--Schwarz, then homogeneity. This includes constant summands.

Summation and integration bound the expected supremum by $(16\ell/n)^\ell$. There are at most $\binom n\ell(\ell+1)^2 2^\ell$ discrete choices. Markov's inequality and $\binom n\ell\le(en/\ell)^\ell$ prove the claim by summing a geometric majorant. For instance $C_0=1024$ suffices.
\end{proof}

In particular we may choose a direction $e$ of norm one \emph{after} seeing the data and use $w_i=P_i e$ throughout. Take $c$ from the final orthonormal basis and pad with zeros. The same statement holds for shorter vectors.

By retaining only length terms, every set $S$ of $h$ original rows satisfies
\begin{equation}\label{eq:length}
       \prod_{i\in S}\norm{Y_i}^2\le(C_0 qDv)^h\le(C_0 h b)^h .
\end{equation}
This one inequality ensures a reported row of squared error $O(hb)$. The direction terms will allow us to save the factor $h$ when we search over averages.

\section{Comparing sites by a finite game}\label{sec:game}

A proposal consists of a site $a_i\in\RR^d$ and an integer $k_i$ with $0\le k_i<n/2$. Different proposals may use different budgets. This is essential when the number of edits is unknown.

\begin{proposition}\label{prop:game}
There is a deterministic polynomial-time rule choosing a winner between two proposals. On the event of Lemma~\ref{lem:product}, for every allowed report and every pair of proposals at once, side $i$ wins if
\begin{equation}\label{eq:win}
 k_i=k,\qquad \norm{a_i-\mu}\le t/1024,\qquad
         t^2>C b,\qquad t=\norm{a_1-a_2}.
\end{equation}
\end{proposition}

\subsection{Public rules}

Set $h_i=n-2k_i$ and $g=n-k_1-k_2=(h_1+h_2)/2\ge1$. Equal locations tie, resolved in favor of side one. Otherwise a reported row within $t/64$ of $a_i$ is near $i$. The two near classes are disjoint. Call all other rows outer.

\begin{enumerate}
\item Process the near rows first in index order and then the outer rows in index order. On each row, side one may skip it by spending one of its $k_1$ tokens. If it passes, side two gets the same option with its own $k_2$ tokens. If neither skips, classify this common row as described below. Terminate immediately \emph{after classifying} the $g$th common row. The skip budgets guarantee that this many exist.
\item The first common row near $i$ is its pivot and is classified as joint. Every further common row near $i$ is classified as directional for the opposite side. Write $b_i$ for the pivot when present and $a_i$ otherwise.
\item Assign a common outer row $x$ to side one if
\[
   \ps{x-b_1}{b_2-b_1}\ge\norm{b_2-b_1}^2/2,
\]
and to side two otherwise. The assigned side $i$ classifies the row either as directional for itself, for free, or as joint by spending
\[
                 \left\lceil g t^2/\norm{x-a_i}^2\right\rceil
\]
from its separate budget of $100g$. This latter choice, called an outer update by $i$, is legal exactly when affordable.
\item Write $j$ for the number of joint rows and $m_i$ for the number directional for $i$. Thus $j+m_1+m_2=g$. Start $s_i$ as the indicator of a pivot for side $i$. If both pivots exist and $j>2$, reset $s_i$ to zero for the side making the first outer update. Call that side the appender. Put $z_i=j-s_i$.
\item When $s_1+s_2\le1$, declare a side satisfying $z_i+2m_i\ge h_i$ the loser. Otherwise both pivots exist and $j=2$. Declare a side satisfying $z_i+2m_i\ge h_i-1$ the loser. Use the first qualifying side in either case. A loser exists since the two left sides sum to $h_1+h_2-s_1-s_2$. In the second case the loser has $z_i=1$ and $m_i\ge\lceil h_i/2\rceil-1$.
\end{enumerate}

Compute the winner by backward induction. A public state records scan position, phase (first skip option, second option or pending classification), remaining skip tokens, pivot indices or absence, remaining costs, common and directional counts, and first outer updater if any. Each field has $O(n+1)$ values. Transitions and payoffs depend only on these fields and the input. Each row takes at most three moves, and the cost tests can use squared rational distances. This gives polynomial bit complexity. Strategies used to \emph{prove} that a player can force a win may use the entire history. A winning strategy in the unfolded tree implies a winning backward-induction value at the root, even if the algorithm cannot reproduce that strategy.

\subsection{The strategy using the truth}

Assume \eqref{eq:win} and call side $i$ the true side, with opposite side $o$. Keep a fixed set of $n-k$ unchanged rows, skipping every row outside it whenever offered. This needs at most $k$ skips. Every common row is then unchanged. After processing the near rows set
\[
           e=(b_o-b_i)/\norm{b_o-b_i}.
\]
The true side keeps a private history of updates for use in Lemma~\ref{lem:product}. Update first on the opposite pivot if it exists. When assigned an outer row $x$ with residual $Y=x-\mu$, choose directional if
\[
                        |\ps{P e}{Y}|\ge t/8
\]
where $P$ projects onto the preceding private updates. Otherwise choose joint and update on $Y$. Outer updates by the other player never enlarge this private span.

Every outer row assigned to the true side satisfies
\[
 \ps{e}{Y}\ge (1-2/64)t/2-(1/64+1/1024)t>0.46t .
\]
Consequently its innovation $V=(I-P)Y$ at a true outer update has $|\ps{e}{V}|>t/4$. Bessel's inequality gives
\begin{equation}\label{eq:energy}
           \sum_{\text{true outer updates}}t^2/\norm V^2\le16
\end{equation}
including any proposed next update. As $\norm Y\le(17/16)\norm{x-a_i}$ on outer rows, the total rounded cost is at most $(16(17/16)^2+1)g<100g$. All these moves are legal.

If the opposite pivot exists, after its update the distance of $e$ to the span is at most
\[
         \norm{b_i-\mu}/\norm{b_o-b_i}<1/32 .
\]
This persists at later steps. For every other row near $o$, the residual differs from $b_o-b_i$ by at most $2t/64+\norm{b_i-\mu}$. Thus $|\ps{P e}{Y}|\ge t/8$ for these rows at any point after the opposite pivot.

\subsection{A loss would violate the product bound}

Suppose the true side loses. Write $z=z_i$, $m=m_i$. Select the opposite pivot first if present. Then select all joint outer rows and all rows directional for the true side in original index order. Finally, if the true side is the appender, put its own pivot last as a nonupdate length row. There are $\ell=z+m\ge h/2$ rows. The order is allowed by Lemma~\ref{lem:product}. Restoring the near nonpivots to index order does not change any outer update decision because those near rows do not update. Use the private updates just described and $w=P e$. If $z=0$, there is no opposite pivot and no outer update. No directional charge on the true side is then possible, contradicting $\ell\ge h/2$. Hence $z\ge1$.

\para{Length factors.}
For each of the $z$ nondirectional rows use length $\norm V$ at an update and $\norm Y$ otherwise. The sum of $t^2$ divided by squared lengths over joint outer rows is bounded by an absolute constant. This follows from \eqref{eq:energy} on true updates. For opposite updates, use the public cost cap and $\norm{x-a_o}\le C'\norm Y$, which follows from $\norm{x-a_i}>t/64$ and \eqref{eq:win}. The opposite pivot, if present, has length comparable to $t$.

An appended pivot can have small length $\alpha=\norm{b_i-\mu}$. In this case the true side made an outer update after the opposite pivot. At that update $\norm{(I-P)e}\le2\alpha/t$ and $|\ps{e}{V}|>t/4$. Consequently $\alpha>0$ and $\alpha\norm V\ge t^2/8$. Pair these two lengths. For the remaining $a$ lengths, the product of their squares is at least $(c a t^2)^a$ by the arithmetic-geometric mean inequality, with empty product one. Since $(a/\ell)^a\ge e^{-\ell/e}$ for $a>0$, and the possible pair loses at most a factor $64\ell^2$ relative to $(\ell t^2)^2$, the normalized length factors in \eqref{eq:product} contribute at least
\[
               c^\ell T^z,\qquad T=t^2\ell^2/(nD).
\]
Here and below $c>0$ may decrease by an absolute factor. Ordinary lengths dominate innovation lengths.

\para{Direction factors.}
Set $J=(t^2\ell/n)^r/H$. By \eqref{eq:win},
\[
             T>(C/4)v,\qquad J>(C/2)^r/\varepsilon .
\]
If $m>0$, the final private span is nonzero. Let $\Lambda$ be the operator norm of the compression of $\Sigma$ there. The directional factors contribute at least $(A/64)^m$ for $A=t^2\ell/(n\Lambda)>C/2$. For $r=1$ we have $T=\ell J$, so even one length factor pays $1/\varepsilon$ and all $\ell$ factors pay a constant times $C$ each. For $r>1$ and $m=0$, the second losing rule is impossible and $z\ge h$, which also suffices.

Now take $r>1$, $m>0$. Among the orthonormal private innovations there is one, say $f=V/\norm V$, satisfying
\[
                    f^\top\Sigma^{r-1}f\ge\Lambda^{r-1}/\ell .
\]
Indeed their quadratic forms sum to the trace of the compression of $\Sigma^{r-1}$. This dominates the value on a unit maximizer of $\Sigma$ in the span, which is at least $\Lambda^{r-1}$ by convexity in an eigenbasis. At this update one can use the third term of \eqref{eq:product} in place of the ordinary length term. Relative to the innovation length already used, we can thus multiply the lower bound by
\[
             \max\{1,D\Lambda^{r-1}/(\ell H)\}
                 =\max\{1,J/(T A^{r-1})\}.
\]
This works also for the update paired with the appended pivot.

If $m\ge r-1$, the resulting bound is at least $c^\ell T^{z-1}J A^{m-r+1}$. Otherwise $z+2m\ge h$. Take the power $\theta=m/(r-1)$ of the second option in the maximum to obtain $c^\ell T^{z-\theta}J^\theta$. Here $z-\theta\ge h(1-\theta)$ because $2(r-1)\le h-1$. In both cases the lower bound exceeds $(c C)^\ell/\varepsilon$, contradicting \eqref{eq:product} for large enough $C$. This proves Proposition~\ref{prop:game}.

\begin{corollary}\label{cor:list}
On a finite nonempty list, compare every pair once. Give each proposal the maximum distance to a site it lost to, or zero if undefeated. Return a site of minimum score. If the list contains a proposal of budget $k$ within $e_0$ of $\mu$, the returned site has error at most $1025e_0+\sqrt{C b}$ on the same event.
\end{corollary}

\begin{proof}
The indicated proposal scores at most $\max(1024e_0,\sqrt{Cb})$. Its direct comparison with a minimizing proposal bounds their distance by this same quantity.
\end{proof}

\section{Obtaining a weighted majority}\label{sec:weight}

Comparison alone does not supply an accurate location. For example, Equation~\eqref{eq:length} only ensures a reported row of squared error $O(hb)$. We now remove this factor for
\begin{equation}\label{eq:middle}
                     h\ge M,\qquad \varepsilon\ge2^{-h^2},
\end{equation}
where $M$ is a sufficiently large absolute integer. Fix $K=10^5$, $\eta=1/(2K)$, and define
\[
 m=M+\left\lceil\frac{\log_2(1/\varepsilon)}h\right\rceil,\qquad
 U=2^m,\qquad s_*=q(DU/h+\lambda U^2).
\]
In particular $m\le 2h$. We will try multiple squared scales $s$ without knowing $s_*$. For every $s\ge s_*$ we require a guarantee that applies to any pilot $z$ with squared error at most $E$.

\subsection{A sum over two disjoint uses of the sample}

Write $\norm y_G^2=y^\top G y$ for $G\succeq0$ with $\tr G\le1$. For disjoint subsets $A,J$ of the original positions in natural order, use the updates $A$ to form the preceding projections $P_i$ as in Section~\ref{sec:histories}. For $s>0$ let
\begin{align*}
 a_i&=\frac{U\norm{Y_i}^2}{hs},\\
 Z(s)&=\sum_{A\cap J=\varnothing}
   \left(\prod_{i\in A}a_i\right)
   \sup_{G\succeq0,\ \tr G\le1}
   \prod_{i\in J}\frac{4U^2}{s}\norm{P_iY_i}_G^2 .
\end{align*}
The row costs in $A$ and $J$ have different confidence powers. No row incurs both.

\begin{lemma}\label{lem:sum}
With probability at least $1-\varepsilon$ on the clean sample,
\[
       \log_2 Z(s)\le(m-M+C_1)h \qquad(s\ge s_*)
\]
for an absolute $C_1$ independent of $M$.
\end{lemma}

\begin{proof}
By monotonicity take $s=s_*$. Fix $A,J$ of sizes $a,j$. Use the chronological orthonormal basis from $A$, padding coordinates to length $a$ with zeros. For $i\in J$, the coordinates of $P_iY_i$ after the preceding basis are zero. A test matrix compressed to this final span remains positive semidefinite of trace at most one.

For fixed vectors $y_i$ in these coordinates, the supremum of $\prod_{i\in J} y_i^\top G y_i$ is at most $C^j$ times the maximum of $\prod_{i\in J}\ps{f}{y_i}^2$ over unit vectors $f$. Indeed for a positive product let $\xi$ be centered Gaussian of covariance $G$. Then
\[
 \EE\log\ps{\xi}{y_i}^2
 =\log(y_i^\top G y_i)+\EE\log N^2,\qquad N\sim N(0,1).
\]
The latter constant is finite. Normalizing $\xi$ to a unit vector can only increase the expected log product since $\EE\log\norm{\xi}^2\le\log\tr G\le0$. The cases $j=0$ and $a=0$ are immediate.

The maximum is at most $2^{a+j}$ times the spherical average by the polynomial argument in Lemma~\ref{lem:product}, now with dimension bound $\binom{a+j-1}{j}$. For fixed coefficients $f$, each projection uses only the preceding basis and a vector of norm at most one. The conditional expected costs in $A$ and $J$ are respectively at most $UD/(hs_*)\le1/q$ and $4U^2\lambda/s_*\le4/q$. Thus
\[
          \EE Z(s_*)\le(1+C'/q)^n\le 2^{C_1h}.
\]
Use Markov's inequality and $\log_2(1/\varepsilon)\le(m-M)h$.
\end{proof}

\subsection{A bound on removed and distant mass}

At the guess $s$ use the following initial weights on the report, with pilot $z$ and squared allowance $E\ge0$:
\begin{equation}\label{eq:weights}
 a'(x)=\frac U{hs}(\norm{x-z}^2/2-E)_+,\qquad
 w(x)=1-\frac{\min\{m,\lfloor\log_2(1+a'(x))\rfloor\}}m .
\end{equation}
Write $T=s+\eta E$. The following bound accounts jointly for downweighting and for later filtering. Separately bounding each loss by a constant multiple of $h$ would not suffice.

\begin{lemma}\label{lem:margin}
On the event of Lemma~\ref{lem:sum}, for every set $S$ of $n-k$ unchanged positions, every $s\ge s_*$, $\norm{z-\mu}^2\le E$ and test $G\succeq0$, $\tr G\le1$, put
\[
                w_i=w(x_i),\qquad p_i=\min(1,\norm{Y_i}_G^2/T).
\]
For sufficiently large absolute $M$ one has
\begin{equation}\label{eq:margin}
          \sum_{i\in S}(1-w_i+2w_i p_i)\le h-20 .
\end{equation}
\end{lemma}

\begin{proof}
On $S$, $a'(x_i)\le a_i$, and $a'(x_i)\ge a_i/8$ if $\norm{Y_i}^2\ge16E$. In particular, for $a_i>0$,
\begin{equation}\label{eq:weightbound}
 m w_i\norm{Y_i}^2(1+1/a_i)\le C_2'(hs+mE).
\end{equation}
Indeed $\norm{Y_i}^2/a_i=hs/U$ and $m\le U$. For the other term use $16E$ below the indicated threshold. Above it $w_i>0$ requires $a_i<8U$ and $mw_i\le1+\log_2(8U/a_i)$. The function $x(1+\log_2(8/x))$ is bounded on $(0,8]$.

Fix the data and the test. Construct a branching process through $S$ in order. At position $i$ keep the following options with the indicated weights, using the preceding $A$ choices to determine $P_i$:
\[
 \begin{array}{c|c|l}
 \text{choice} &\text{weight}&\text{availability}\\ \hline
 \text{skip}&1&\text{always}\\
 A&a_i&\text{always}\\
 J&4U^2\norm{P_iY_i}_G^2/T& p_i\le 4\norm{P_iY_i}_G^2/T .
 \end{array}
\]
Let $F_i$ be the sum of the available weights and choose in proportion to weight. Every path gives a distinct pair $(A,J)$, and $T\ge s$. Thus the sum of path products is at most $Z(s)$ and equals $\EE_{\rm path}\prod_i F_i$. Jensen's inequality gives
\[
                  \log_2 Z(s)\ge \EE_{\rm path}\sum_i\log_2 F_i .
\]

When $J$ is available, $F_i\ge(1-p_i)(1+a_i)+p_i U^2$. By concavity and $\log_2(1+a_i)\ge m(1-w_i)$,
\[
 \log_2 F_i\ge (1-p_i)\log_2(1+a_i)+2mp_i
                       \ge m(1-w_i+2w_i p_i).
\]
When $J$ is unavailable, the deficit from this last target is at most $2m w_i p_i$. In this case $\norm{P_iY_i}_G<\sqrt{Tp_i}/2$, so $p_i\le4\norm{V_i}_G^2/T$ by the triangle inequality for the seminorm. The innovation $V_i$ is nonzero and $a_i>0$. Set $f_i=V_i/\norm{V_i}$. The probability of an $A$ update here, conditional on the path so far, is $a_i/(1+a_i)$. By \eqref{eq:weightbound} the deficit is therefore at most
\[
 \frac{8C_2'(hs+mE)}T
       \cdot\frac{a_i}{1+a_i}\cdot f_i^\top G f_i .
\]
On taking expectations this charges only actual updates. Their nonzero innovations after normalization are orthonormal on every path, hence their test values sum to at most one. This argument conditions only on auxiliary choices in a fixed tree. It places no independence requirement on $G$, $z$ or $S$.

Combining the bounds gives
\[
 m\sum_{i\in S}(1-w_i+2w_i p_i)
 \le (m-M+C_1)h+8C_2'(1+2/\eta)h .
\]
Choose $M\ge100$ exceeding $C_1+8C_2'(1+2/\eta)+40$. Since $m\le2h$, this proves \eqref{eq:margin}.
\end{proof}

\section{A filter that preserves the margin}\label{sec:filter}

For an initial vector $w_i$ from \eqref{eq:weights}, let $W_0=\sum_i w_i$ over all reports. On the event of Lemma~\ref{lem:margin} the initial mass on $S$ satisfies, for every admissible test,
\begin{equation}\label{eq:surplus}
 \sum_{i\in S}w_i-W_0/2
 \ \ge\ \frac{h-\sum_{i\in S}(1-w_i)}2
 \ \ge\ 10+\sum_{i\in S} w_i p_i .
\end{equation}
Indeed the complement has weight at most $k$. In particular $W_0\ge20$.

\para{Algorithm.}
Start the current weights $\omega_i$ at $w_i$. If $W_0=0$ return the pilot. While the current mass $W=\sum_i\omega_i$ exceeds $W_0/2$, form the normalized weighted covariance
\[
 V=\frac1W\sum_i\omega_i(x_i-\bar x)(x_i-\bar x)^\top,\qquad
                  \bar x=\frac1W\sum_i\omega_i x_i .
\]
Return $\bar x$ if $V=0$. Otherwise take a unit vector $f$ with $\sigma^2=f^\top V f\ge\norm V_{\op}/4$, and let $a$ be a weighted median of $\ps f{x_i}$. Use scores
\[
      u_i=(\ps f{x_i}-a)^2\,\one_{\{|\ps f{x_i}-a|\ge\sigma/2\}} .
\]
Choose the largest step preserving nonnegativity and total mass at least $W_0/2$ before rounding,
\[
 \beta=\min\left\{\min_{i:\,\omega_i>0,\,u_i>0}\frac1{u_i},
                        \frac{W-W_0/2}{\sum_i\omega_i u_i}\right\}.
\]
Replace $\omega_i$ by $\omega_i(1-\beta u_i)$. Round each of these weights down to a multiple of $1/(1024 n^2)$. On leaving the loop return the resulting weighted mean, or the pilot if the mass vanishes.

The weighted squared deviations about $a$ sum to at least $W\sigma^2$, so $\sum_i\omega_i u_i\ge3W\sigma^2/4>0$. The step size is well defined and each nonterminal step kills a positive weight. There are at most $n+1$ steps. The cumulative rounding loss is less than one.

\begin{lemma}\label{lem:filter}
Under the hypotheses of Lemma~\ref{lem:margin}, this procedure returns a point of squared error at most $KT$.
\end{lemma}

\begin{proof}
Consider the initial sequence of steps for which $\sigma^2>1024T$. We show inductively that after each prefix, for every unit $f$, the remaining mass on $S$ with $|\ps f{Y_i}|\le4\sqrt T$ exceeds $W_0/2$. This puts every weighted median in the corresponding interval and prevents termination by loss of mass during the prefix.

Indeed, suppose the assertion held before each step in that prefix. At such a step along $f_l$, a positive score on $S$ requires projected distance from the median greater than $16\sqrt T$. Its score is at most $4\ps{f_l}{Y_i}^2$ because the median is within $4\sqrt T$ of the true projection. Moreover, by the lower bound on total scores and the fact that the aggregate mass loss before rounding sums to at most $W_0/2$,
\[
             \sum_l\beta_l\le4/(3\cdot1024T).
\]
For any current test direction $f$, take
\[
                  G=4T\sum_l\beta_l f_l f_l^\top+ff^\top/16 .
\]
Its trace is below one. For each row of $S$, the mass already lost plus the mass still present outside the indicated interval is at most $w_i p_i$ plus its accumulated rounding loss. Outside the interval $p_i=1$. Inside, fractional deletions are bounded by the sum of their individual fractions, capped at one. This proves the assertion by \eqref{eq:surplus}, also for the empty prefix.

There is consequently a state with $\norm V_{\op}\le4096T$ and all medians in their intervals, including the possibility $V=0$. The weighted mean there has error at most $(4+\sqrt{8192})\sqrt T$. To see this, project in its error direction and use that at least half of the weight lies on the other side of a median. All future weights are coordinatewise smaller and have total at least $W_0/2-1\ge0.45W_0$. Applying Cauchy--Schwarz in the direction of displacement from this mean bounds the displacement by $\sqrt{4096T/0.45}<100\sqrt T$. The squared error is less than $10^5 T$.
\end{proof}

\subsection{Generating a proposal at each guess}

Fix a declared budget and assume for analysis that it equals $k$. Work on the two events in Lemmas~\ref{lem:product} and~\ref{lem:sum}. In range \eqref{eq:middle} we have
\begin{equation}\label{eq:scale}
                       b\lesssim s_*\lesssim_M b .
\end{equation}
For the right inequality use $U\le 2^{M+1}v$ and $v^{2-h/r}\le4$, since the exponent is zero or $1/r$ and $v\le2^h$. For the left put $d_*=D/\lambda$. We have $(H/\varepsilon)^{1/r}\le\lambda d_*^{1/r}v^2$. If $d_*^{1-1/r}\ge hv$, this last bound is at most $Dv/h$. Otherwise $d_*^{1/r}\le(hv)^{1/(r-1)}$, bounded by a universal constant for $h\ge100$. In particular the left constant is independent of $M$.

Use Corollary~\ref{cor:list} on all observed locations at this one declaration. Equation~\eqref{eq:length} applied to $h$ unchanged rows supplies a location of squared error at most $C_0 h b$. The returned pilot therefore has squared error at most $C_p h s_*$ for an absolute integer $C_p$. This is the only property of the pilot required in Lemma~\ref{lem:margin}.

For each squared scale $s$ begin with this pilot and $E=C_p h s$. Recompute \eqref{eq:weights} on the original report at every iteration. Replace the pilot with the filter output and $E$ with $Ks+E/2$. At any $s\ge s_*$ these remain valid squared allowances by Lemma~\ref{lem:filter}. After $\lceil\log_2(C_p h+1)\rceil$ iterations, the output has squared error at most $(2K+1)s$. No union bound over guesses or iterations is needed.

\para{Exact implementation.}
For all real inputs choose the best Rayleigh quotient among nonzero $V^j e_i$ for the coordinate vectors and $j=\lceil\log_2(2d)\rceil$. Some coordinate has squared overlap at least $1/d$ with a top unit eigenvector. For it the fraction of powered squared norm below half the top eigenvalue is at most $d4^{-j}$. This gives the required quotient. Direction normalization cancels from the threshold and the products $\beta u_i$. Use the lower weighted median, deterministic ties by index and integer comparisons with powers of two. For the bit bound suppose now that the inputs are rational. All covariance computations start from the supplied rows and weights of denominator $m$ or $1024 n^2$. For instance, clear one common denominator for the entries of $V$. The numerator of each entry of $V^j$ is a sum of at most $d^{j-1}$ products of $j$ cleared entries, and its denominator divides the $j$th power of that common denominator. The powered quantities enter comparisons and the rational step before rounding only. What persists is a vector of bounded-grid weights. Every updated pilot is recomputed as a mean of input rows at those weights, or at the initial denominator $m$, or is unchanged. The allowance follows the explicit linear recurrence with dyadic denominator growth. Thus the stored numbers have polynomial bit length independent of all previous covariance powers.

\subsection{Finding a scale from the pilot}

There is no need to know $s_*$ or to try a grid depending on the numerical range of the data. Include the original pilot $z$ as a proposal. For every reported row $x$ with $D_x=\norm{x-z}^2>0$, include the preceding iterated answers for all guesses
\begin{equation}\label{eq:guesses}
                 s=D_x/2^i,\qquad
          0\le i\le\lceil\log_2(2(C_p+1)h)\rceil .
\end{equation}

\begin{lemma}\label{lem:scales}
Under \eqref{eq:middle}, on the two events used in this section, the proposals at the true declaration include a site of squared error $O(b)$.
\end{lemma}
\begin{proof}
Write $e_0=\norm{z-\mu}$. The pilot works if $e_0^2\le4K s_*$. Otherwise consider, only in the proof, one pass with scale $s_*$ and allowance $E=e_0^2$. Its error is at most $\sqrt{3/4}\,e_0$ by Lemma~\ref{lem:filter}, so its displacement from $z$ is greater than $e_0/8$. The output is a convex combination of rows with positive initial weight at these theoretical parameters. Some such row must satisfy $D_x>e_0^2/64>s_*$. Positive weight in \eqref{eq:weights} requires $a'(x)<U$, hence
\[
                 D_x<2(e_0^2+hs_*)\le2(C_p+1)hs_* .
\]
Thus \eqref{eq:guesses} includes a scale in $[s_*,2s_*)$. The actual iteration there uses the computable allowance $C_p h s$, giving the claim by \eqref{eq:scale}.
\end{proof}

\section{Finding a proposal at every confidence}\label{sec:assembly}

At very high confidence there is a simpler way to supply a good proposal. On each set of $h$ original rows, either some row is already close to truth or enough of the residuals are nearly orthogonal for their average to be accurate. We will need this only when the dimension is large enough to enumerate all subsets.

\begin{lemma}\label{lem:subset}
Suppose $v>2^h$ and $h\ge M$, increasing the absolute $M$ if necessary. On the event of Lemma~\ref{lem:product}, every set of $h$ original rows has a nonempty subset whose arithmetic mean has squared error at most $2\exp(1)C_0 b$.
\end{lemma}
\begin{proof}
Write $a_i=\norm{Y_i}^2/b$ on the chosen set. A singleton suffices unless every $a_i>1$. In index order update at every row. Mark a row bad if
\[
                   \norm{P_i Y_i}>\norm{Y_i}/h .
\]
Let $m$ count the bad rows and $N=h-m\ge1$ the others. The first row is good.

There exists a unit vector $e$ in the final span for which
\[
    \prod_{\rm bad}\ps{e}{P_iY_i}^2
           \ge (c/h)^m\prod_{\rm bad}\norm{P_iY_i}^2 .
\]
Indeed normalize a standard Gaussian vector in the span, whose dimension is at most $h$. The expected log of each squared projection is at least the log of its squared length plus $\EE\log Z^2-\log h$ for $Z\sim\NN(0,1)$, by Jensen's inequality for the normalizing factor. Sum these bounds and maximize. If $m=0$ there is nothing to prove about the direction.

Use $w_i=P_i e$ and retain the direction terms for bad rows and the length terms for good rows in \eqref{eq:product}. For the former use $\Lambda_i\le\lambda$ and $b/(q\lambda)\ge v^{h/r}$, and for the latter use $b/(qD)\ge v/h$. After division by $(v/h)^h$ this gives
\[
       \left(\prod_i a_i\right)
       \left(\frac{c\,v^{h/r-1}}{h^2}\right)^m\le(C_0 h)^h .
\]
The second base is at least $\exp(1) C_0 h$ since $h/r-1\ge1/2$, $v>2^h$ and $M$ is sufficiently large. Dropping the bad $a_i>1$ gives
\[
          \prod_{\rm good}a_i
          \le(C_0 h)^N\exp(-m)\le(C_0 N)^N ,
\]
as $(h/N)^N\le\exp(m)$. Sort the good $a_i$ increasingly. For some $j$ we have $a_{(j)}\le\exp(1) C_0 j$ by $N!\ge(N/\exp(1))^N$. Any two good rows $i<l$ have
\[
                |\ps{Y_i}{Y_l}|\le\norm{Y_i}\norm{Y_l}/h ,
\]
since the first residual is in the preceding span of the second. The first $j$ rows of the sorted list therefore have average residual of squared norm at most
\[
          \exp(1) C_0 j b\frac{j+j(j-1)/h}{j^2}
                         \le 2\exp(1)C_0 b .
\]
The ordering by residual size and the classification into good and bad are used only for this existence argument.
\end{proof}

\begin{proposition}\label{prop:raw}
Given only the data and $\delta$, a deterministic polynomial-time estimator has squared error at most $C B$ on a clean event of probability at least $1-\delta/4$, simultaneously for all $k$ and all their allowed edits.
\end{proposition}

\begin{proof}
Construct a list for every declaration $0\le k'<n/2$, labeling every site in it by $k'$. Compute all budget-dependent parameters from the declaration being processed, including its own failure parameter
\[
            \varepsilon=\delta\,2^{-h}/8,\qquad h=n-2k'.
\]
At the true declaration $k'=k$ this gives $b\le32 B$, since $h/r\le2$. Always include all reported locations. In each list use the first applicable line of the following table, writing $h$ for that list's overlap.
\begin{center}
\begin{tabular}{@{}ll@{}}
\toprule
Condition & Additional proposals \\
\midrule
$h<M$ & None \\
$\varepsilon\ge 2^{-h^2}$ & Pilot and iterates at \eqref{eq:guesses} \\
$d^2\le 2^h$ or $n\ge3h$ & None \\
Otherwise & Means of all nonempty subsets \\
\bottomrule
\end{tabular}
\end{center}
Apply Corollary~\ref{cor:list} to the union, retaining the budget labels.

Fix an allowed $k$ and analyze the list with $k'=k$. Work on the event of Lemma~\ref{lem:product}. For $h<M$, a location of squared error $\le C_0 M b$ is present by \eqref{eq:length} on $h$ unchanged positions. The second line follows from Lemma~\ref{lem:scales} except with an additional failure probability at most $\varepsilon$. The last line follows from Lemma~\ref{lem:subset}, again using $h$ unchanged rows. The algorithm enumerates the means of subsets of the \emph{reported} array.

In the third line $v>2^h$. First take $d\le2^{h/2}$. Then $Dv\le dH^{1/r}v\le(H/\varepsilon)^{1/r}$ since $h/r-1\ge1/2$. By Markov's inequality, independence and a union bound, the probability that at least $h$ original rows have squared error exceeding $8b$ is at most
\[
                 \binom nh(D/(8b))^h\le(e/(8v))^h\le\varepsilon .
\]
At least $h$ original positions survive. If instead $n\ge3h$, at least $2h$ original positions survive. The probability of at least $2h$ original rows of squared error exceeding $64b$ is at most
\[
       \binom n{2h}(D/(64b))^{2h}\le(e h/(128 v))^{2h}\le\varepsilon ,
\]
using $h^2\le2\cdot2^h$. Thus the true list has the required site outside at most two events of probability $\varepsilon$ each. Corollary~\ref{cor:list} works even if a different declaration wins. Taking the union of exceptional events across all possible true budgets costs at most $\sum_{h=1}^n2\delta\,2^{-h}/8\le\delta/4$. The $h$ in the exponent of the rate is what makes simultaneous coverage possible without a growing factor.

The only exponential enumeration occurs when $n<3h$ and $d>2^{h/2}$. Then $2^n<d^6$, and each site is a mean of original input rows. In the filter branch $m\le2h$ and each row generates only $O(\log(2h))$ guesses. Computing $m$, the truncated logarithm in \eqref{eq:weights}, the capped costs and the downward weight rounding uses only bounded searches by comparisons with rational thresholds. In particular, to compute $m$ compare $\varepsilon$ to $2^{-ih}$ for $0\le i\le h$. For the public cost one needs at most $100g+1$ as a sentinel for an unaffordable move. The grid for downward rounding has only $1024n^2+1$ indices since all weights lie in $[0,1]$. Subset sums can use the product of the input denominators as common denominator, adding at most the total input bit length before normalization by the count. All universal constants needed by the algorithm can be fixed by rounding the indicated bounds up to sufficiently large integers. These observations and Sections~\ref{sec:game} and~\ref{sec:filter} prove the operation and bit bounds.

For general $\Sigma$, use ceilings $\Sigma+j^{-1}I$ with the same algorithm. The limsup of their clean success events has probability at least $1-\delta/4$. On this event continuity gives the conclusion for every allowed report. All clean events can be taken Borel, using compact suprema of continuous functions of the test parameters in the product and sum bounds. With deterministic tie breaks the estimator itself is Borel by its finite comparison and arithmetic construction.
\end{proof}

\section{How much calibration is needed?}\label{sec:calibration}

We finish Theorem~\ref{thm:main}. Call the procedure of Proposition~\ref{prop:raw} the raw estimator. Its error has the desired order whenever $B$ exceeds $\lambda$ by a fixed positive fraction of $B$. The remaining case is handled by blocks. Write
\[
              j_0=4\big(k+\lceil\log_2(2/\delta)\rceil\big).
\]
For $1\le j\le n$, form $j$ consecutive disjoint blocks of length $\lfloor n/j\rfloor$, dropping the remainder. Let $Z_j$ be the raw estimator on their reported averages at failure input $\min(1/4,2^{-j})$.

\begin{lemma}\label{lem:blocks}
With probability at least $1-\delta/2$, for all allowed budgets and edits,
\[
          \norm{Z_j-\mu}^2\lesssim (D+j\lambda)/n
                                 \qquad (j_0\le j\le n).
\]
\end{lemma}

\begin{proof}
For each such $j$ the original block averages are independent of one another, with common mean $\mu$ and covariance bounded by $\Sigma_j=2j\Sigma/n$. At most $k$ averages change. We have $h_j=j-2k\ge j/2$, $r_j=\lceil h_j/2\rceil\ge j/4$ and $(2^j)^{1/h_j}\le4$. Consequently Proposition~\ref{prop:raw} gives the bound, since
\[
      \tr(\Sigma_j^{r_j})^{1/r_j}
          \le\norm{\Sigma_j}_{\op}+\tr(\Sigma_j)/r_j
\]
by $H\le\lambda^{r-1}D$ applied to the new parameters and concavity. For each $j$ use the simultaneous event in Proposition~\ref{prop:raw} for all admissible numbers of edited blocks. Sum over $j$ beginning at $4\lceil\log_2(2/\delta)\rceil$, the smallest possible $j_0$. There is no independence requirement across blockings.
\end{proof}

The following elementary comparisons clarify both calibration arguments. We always have
\begin{equation}\label{eq:floor}
       F\ge (D+(2k+L)\lambda)/n .
\end{equation}
Indeed $q-1=2k/h$ and $\exp(L/r)-1\ge L/n$. If $j_0>n$ then $k+L\gtrsim n$, hence $B\lesssim F$. When $j_0\le n$ we have $B\lesssim D/n+\lambda$ by $h\ge n/2$, $L=O(n)$ and the same trace bound as in Lemma~\ref{lem:blocks}.

\para{Given the budget.}
If $j_0\le n$ use $Z_{j_0}$, and otherwise use the raw estimator on the full sample at failure input $\delta$. Lemma~\ref{lem:blocks}, Proposition~\ref{prop:raw} and \eqref{eq:floor} prove the claim.

\para{Given the operator scale instead.}
For $b_0=0$ use the strict majority location with fallback to the first row. Otherwise compute all $Z_j$ as well as the raw estimate $Z$ on the full sample. Choose the smallest $i$ for which
\[
              \norm{Z_i-Z_l}^2\le C_4 b_0 l/n
                       \qquad\text{for every } i\le l\le n .
\]
Use $Z_i$ if $\norm{Z_i-Z}^2\le C_5 b_0$, otherwise use $Z$. Take $C_4$ sufficiently large and then $C_5$ sufficiently large. Neither test uses $k$ or $D$.

Work on the simultaneous block and full-sample events. If $j_0>n$ or $D>n\lambda$, then $B\lesssim F$ and the adjustment costs only $O(\lambda)$ in squared distance. Otherwise
\[
                     j_*=\max(j_0,\lceil D/\lambda\rceil)\le n
\]
passes by Lemma~\ref{lem:blocks}. Hence $i\le j_*$ and comparison to $j_*$ shows $\norm{Z_i-\mu}^2\lesssim (D+j_*\lambda)/n\lesssim F$. Since $B=O(\lambda)$ in this case, both $Z_i$ and $Z$ lie within $O(\sqrt\lambda)$ of truth and the adjustment is accepted. This proves the calibrated guarantees on the same two events for every budget. All tests in the scale-assisted procedure are valid on this event for every $b_0$ in the indicated range. Computing $j_0$ is needed only up to $n$, so comparisons with dyadic thresholds suffice even at arbitrarily small $\delta$. Block means have polynomial bit length and the raw procedure on these means is called just once per blocking.

\para{Neither input.}
The raw estimator attains $O(B)$. To see the possible price of adaptation, a rule exact with probability at least $1-\delta$ at zero variance for every allowed budget must return any strict majority point with at least that probability on the given report. Indeed a constant sample at that point could have been edited into the report. Even positive ceilings tending to zero suffice to force this property for any uniformly rate-adaptive rule.

Fix any budget $k$ and any nonzero $\Sigma$. Take a top unit eigenvector $v_1$. In this direction use mass $7/8$ at zero and $1/8$ at a positive value chosen for variance $\lambda$. Its squared mean is $\lambda/7$. Fill the orthogonal complement independently in each row with zero except with probability $1/(20n)$, when we use an independent centered Gaussian of covariance $20n(\Sigma-\lambda v_1v_1^\top)$. The total covariance is exactly $\Sigma$. By Markov's inequality the first component has a strict majority of zeros with probability at least $3/4$. All complementary components vanish with probability at least $19/20$. Even making no edits gives probability at least $(3/4)(19/20)(1-\delta)>\delta$ of squared error at least $\lambda/7$. At these same parameters the ordinary minimax bound also applies. Since $B=F+\lambda$, this proves the pointwise lower bound and completes Theorem~\ref{thm:main}.

\para{Scope.}
The guarantee is for location estimation. It does not provide a data-dependent confidence radius of the same order. The finite comparison, the number of scales and the size of the subset list establish polynomial time, with large constants even for the intermediate-confidence regime. Reducing those costs while preserving the dependence on the exact integer overlap is a separate algorithmic problem.

\para{Verification and assistance.}
For a generic bounded binary game, the \href{https://github.com/joshnunley/robust-mean-overlap/tree/v1.0.0}{companion} proves in Lean that a winning strategy tree implies a win by backward induction. The encoding of our public game and the recursion depth are justified in the paper. Lean also checks integer count and loser-threshold implications and selected filter inequalities. Exact rational code implements the public comparison and a single filter pass and supplies finite checks. The statistical arguments, construction of a strategy using the truth, algorithmic assembly and running-time analysis are written proofs. The companion does not implement the full estimator.

The mathematical development, proof checking, writing and companion preparation used substantial AI assistance. In particular an independent AI reading suggested averaging over prediction coefficients. The simultaneous argument here uses a spherical polynomial bound. A further reading suggested the common success event across budgets and the pointwise formulation of the adaptation cost.

\end{document}